\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=27mm,headheight=15pt]{geometry}
\usepackage{booktabs,array,tabularx,longtable}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{enumitem}
\usepackage{listings}
\usepackage[hidelinks,pdftitle={Graceful permutations with prescribed endpoints and zero-rotatable equal-legged spiders},pdfsubject={Graph labelling; research preprint}]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\setlist[itemize,enumerate]{nosep,leftmargin=*}
\setlist[description]{style=nextline,leftmargin=1.5em,itemsep=2pt}
\allowdisplaybreaks[2]
\title{\vspace{-1.2em}\bfseries Graceful permutations with prescribed endpoints\\
and zero-rotatable equal-legged spiders}
\author{Nai Yuming}
\date{26 December 2026}

\begin{document}
\maketitle
\begin{abstract}
A graceful permutation of \(0,\ldots,n-1\) has adjacent absolute
differences \(1,\ldots,n-1\), each appearing once. We give a constructive
proof of the prescribed-endpoint criterion conjectured by Gvozdjak.
Writing \(q=\lfloor n/2\rfloor\), a graceful permutation with first
term \(a\) and last term \(b\), for \(n\ge 2\), exists exactly when
\(a-b\equiv q\pmod 2\), \(1\le |a-b|\le q\), and
\(q\le a+b\le 2(n-1)-q\).
The induction removes alternating blocks of extreme labels and leaves
one contiguous interval with admissible endpoints. Its finite initial
range \(n\le20\) is certified by explicit permutations, included in
the appendix. The construction uses \(O(n)\) integer operations.
We also prove that every equal-legged spider admits a graceful labelling
with any prescribed vertex labelled zero; its construction uses
\(O(kt)\) integer operations for \(k\) legs of length \(t\).
The two proofs share a constructive lemma for alternating rank words.
The existence statements and the attached-leaf corollary are independently
formalized in Lean 4.
\end{abstract}


\section{Introduction}\label{sec:introduction}

Let $T$ be a tree with $m$ edges. A \emph{graceful labelling} of
$T$ is a bijection $f\colon V(T)\to\{0,1,\ldots,m\}$ for which the
induced edge labels $|f(u)-f(v)|$, $uv\in E(T)$, are precisely
$1,2,\ldots,m$, each occurring once. In particular, a graceful labelling
of a path on $n$ vertices can be viewed as a permutation
$(p_0,\ldots,p_{n-1})$ of $\{0,\ldots,n-1\}$ whose successive absolute
differences are $1,\ldots,n-1$. We call such a permutation
\emph{graceful}. We count vertices rather than edges when specifying
the length of a permutation.

The problem of prescribing both terminal labels of a graceful
permutation was formulated by Gvozdjak in his doctoral dissertation
\cite[Conjecture~5.1.1]{gvozdjak2004}. After shifting his labels from
$1,\ldots,n$ to $0,\ldots,n-1$, the conjecture is that, for $n\geq 2$
and $a,b\in\{0,\ldots,n-1\}$, a graceful permutation having first
entry $a$ and last entry $b$ exists exactly when, with
$q=\lfloor n/2\rfloor$,
\[
  a-b\equiv q\pmod{2},\qquad
  0<|a-b|\leq q,\qquad
  q\leq a+b\leq 2(n-1)-q.
\]
Gvozdjak established necessity and reported numerical verification for
paths on at most twenty vertices
\cite[Theorem~5.1.5 and pp.~91--93]{gvozdjak2004}.
Zhang, Zhang and Wang \cite{zhang2017} obtained sufficiency when a
specified endpoint is among $0,\ldots,6$ and a finite reduction for a
fixed endpoint. The interest of this problem extends beyond graceful
labellings of paths: Ollis \cite[Section~5]{ollis2020}, for example,
described applications of prescribed-end graceful permutations to
sequencing problems in dihedral groups and developed constructions
extending suitable shorter permutations.

The first purpose of this paper is to establish sufficiency for every
admissible pair $(a,b)$. The proof is inductive and constructive.
Its main ingredients are alternating paths on two ordered blocks of
integers, a recursively labelled central interval, and a finite
initial range with verifiable witnesses. Alternating paths and
interval-based constructions have precedents in the work of Ollis
\cite[Section~5]{ollis2020} and in the more general $\alpha$-labelling
result of Burgess, Danziger and Traetta
\cite[Lemma~2.4, arXiv version]{burgess2022}, which itself extends a
result of Abrham \cite{abrham1993}. We give the alternating-rank construction explicitly
so that the endpoint proof does not depend on those external results.

A second question concerns placing the extremal label at a prescribed
vertex rather than prescribing two terminal labels. Following the
terminology of Chung and Hwang \cite{chung1981}, a tree is
\emph{$0$-rotatable} if every vertex can receive label zero in some
graceful labelling. A \emph{regular spider} $S(k,t)$ consists of $k$
paths of $t$ edges joined at one common endpoint, so it has $kt+1$
vertices. Rofa \cite{rofa2023} proved $0$-rotatability for equal-leg
spiders with $t\leq 3$ and asked whether it holds for all leg lengths.
The subsequent preprint \cite{rofa2026} establishes the case $t=4$.
The second purpose of this paper is to establish $0$-rotatability of
$S(k,t)$ for arbitrary positive integers $k$ and $t$. We use an
alternating labelling of a path formed by two legs and attach the
remaining legs at a common vertex. The attachment construction is
related to the $\Delta_{+1}$ construction of Stanton and Zarnke (see
\cite[Theorem~2.19]{superdock2014}); its precise form, including the
specified distance of the attachment vertex from the interval boundary,
is proved here.

The two constructions share the alternating-rank machinery, but the
spider result does not require the theorem on simultaneous prescription
of both endpoints. Accordingly, neither result asserts that all
spiders with unequal leg lengths are $0$-rotatable, or that all trees
are graceful.

\begin{theorem}[Prescribed endpoints]\label{thm:endpoints}
Let \(n\ge2\), let \(a,b\in\{0,\ldots,n-1\}\), and write
\(q=\lfloor n/2\rfloor\). There is a graceful permutation of
\(0,\ldots,n-1\) with first term \(a\) and last term \(b\) if and only if
\begin{equation}\label{ep:necessary}
\begin{gathered}
a-b\equiv q\pmod 2,\qquad 1\le |a-b|\le q,\\
q\le a+b\le 2(n-1)-q.
\end{gathered}
\end{equation}
For \(n=1\) the sole possibility is \(a=b=0\).
A permutation can be constructed in \(O(n)\) integer operations.
\end{theorem}

\section{Alternating ranks and one-endpoint permutations}\label{sec:ranks}

Throughout, intervals of integers include both endpoints, and a sequence is indexed from zero. A \emph{graceful permutation} of length \(n\) is a permutation of \(0,\ldots,n-1\) whose successive absolute differences are precisely \(1,\ldots,n-1\).

For \(n\geq 1\), let an \emph{alternating rank sequence} of length \(n\) be a sequence \((r_i)_{i=0}^{n-1}\) such that
\[
 \{r_i:i\text{ even}\}=[0,\lceil n/2\rceil-1],\qquad
 \{r_i:i\text{ odd}\}=[0,\lfloor n/2\rfloor-1],
\]
with each rank occurring once in its respective row, and
\[
 \{r_i+r_{i+1}:0\leq i<n-1\}=[0,n-2].
\]
Empty intervals are understood to be empty sets. We denote a constructed sequence of this kind with first rank \(d\) by \(P(n,d)\). Replacing each rank in the odd row by \(n-1-r_i\) gives a graceful permutation; exchanging the roles of the rows gives another. In either case this is an \(\alpha\)-labelling of the path: all edges join the low row to the high row, and all labels in the low row are smaller than those in the high row. For paths with at least two vertices, a zero rank represents one of the extreme labels.

The final rank in \(P(n,d)\) must be \(e-d\), where \(e=\lfloor(n-1)/2\rfloor\). Indeed, summing the consecutive rank sums counts each rank twice except the first and last, and direct evaluation yields
\[
 2\left(\binom{\lceil n/2\rceil}{2}+\binom{\lfloor n/2\rfloor}{2}\right)
       -\binom{n-1}{2}=e.
\]
Complementing the ranks within their respective rows maps a first rank \(d\) to \(e-d\) and maps each consecutive sum \(x\) to \(n-2-x\).

We shall also use the following concatenation operation. Suppose alternating rank sequences of lengths \(m\) and \(\ell\) both start at rank \(d\). Append the second to the first, increasing each appended rank by the number of points of the first segment in its corresponding row of the entire sequence. The old rank sums are unchanged, the new internal sums are increased by \(m\), and the join has sum
\[
  \left\lfloor\frac{m-1}{2}\right\rfloor-d+
  \left\lfloor\frac m2\right\rfloor+d=m-1.
\]
Thus the three disjoint sets of sums are \([0,m-2]\), \(\{m-1\}\), and \([m,m+\ell-2]\); the two rows contain exactly their required rank intervals. These statements hold for both parities of \(m\).

\begin{lemma}\label{lem:rank-path}\label{lem:rank}
If \(0\leq 2d<n\) and either \(d=0\) or \(n\neq 4d+1\), an alternating rank sequence \(P(n,d)\) exists. It can be constructed using \(O(n)\) integer operations.
\end{lemma}

\begin{proof}
We use induction on \(n\), with the following cases. Write \(e=\lfloor(n-1)/2\rfloor\).
\begin{enumerate}
\item If \(d=0\), put \(r_i=\lfloor i/2\rfloor\). If \(2d>e\), first construct the sequence with first rank \(e-d\), then complement within the rows. This reduces to \(2(e-d)<e\), and preserves the hypotheses.
\item If \(2d=e>0\), then \(n\in\{4d+1,4d+2\}\); the hypotheses exclude the first option. For \(n=4d+2\), concatenate the entries
\[
 d,\quad (i,i)_{i=d+1}^{2d},\quad 0,\quad (i,i+1)_{i=0}^{d-1}.
\]
Each displayed pair contributes two consecutive entries. Each row contains every rank from \(0\) to \(2d\) once. The consecutive sums first run through \([2d+1,4d]\), then give \(2d\), and finally run through \([0,2d-1]\).
\item If \(0<2d<e\), concatenate two sequences with first rank \(d\), of lengths \(2d+2\) and \(n-2d-2\). The first is the reversed basic rank sequence \(r_i=\lfloor(2d+1-i)/2\rfloor\). The second length is at least \(2d+1\), and it satisfies the inductive hypotheses unless \(n-2d-2=4d+1\), or \(n=6d+3\). In that exceptional case use lengths \(2d+4\) and \(4d-1\) instead. Both are smaller than \(n\), both exceed \(2d\), and neither equals \(4d+1\). This last assertion holds also when \(d=1\).
\end{enumerate}
The induction gives existence. For clarity, the excluded case \(n=4d+1\), \(d>0\), is in fact impossible: the two end indices lie in the same row, but their ranks would both equal \(d\).

To obtain the stated operation count, emit each finished block only once. Maintain an offset in each row and a common sign for the unprocessed continuation, composing these affine maps under each complement and concatenation instead of modifying any previously emitted entries. In the exceptional split the auxiliary block of length \(2d+4\) has complemented first rank \(1\). Its subsequent construction is linear in its own length: the case \(d=1\) is explicit, and otherwise the ordinary split emits a fixed-length block and continues, still with first rank \(1\). All nontrivial splits produce disjoint nonempty blocks, each composition costs a constant number of operations, and reflection of an active block can occur at most once before the next split or direct output. Hence the total number of integer operations is proportional to the number of emitted entries.
\end{proof}

\begin{lemma}\label{lem:first-term}
For every \(n\geq 1\) and \(0\leq d<n\), there is a graceful permutation \(A(n,d)\) with first term \(d\). It can be constructed using \(O(n)\) integer operations.
\end{lemma}

\begin{proof}
By complementing every label, it suffices to handle \(2d<n\). Whenever Lemma~\ref{lem:rank-path} applies, take \(P(n,d)\), the even row as the low row, and the odd row as the high row. It remains to treat \(n=4d+1\), \(d>0\). Begin with the reversed basic rank sequence of length \(2d+1\), with ranks \(r_i=\lfloor(2d-i)/2\rfloor\). Keep even-indexed ranks and replace odd-indexed ranks by \(4d-r_i\). This prefix starts at \(d\), ends at zero, uses labels \([0,d]\cup[3d+1,4d]\), and has differences \([2d+1,4d]\).

A graceful permutation \(A(2d,d)\) exists by complementing \(A(2d,d-1)\), which is covered by Lemma~\ref{lem:rank-path}. Append its image under \(x\mapsto 3d-x\). This suffix uses the remaining labels \([d+1,3d]\), begins at \(2d\), and has differences \([1,2d-1]\). Its join to the prefix has difference \(2d\), as required. The operation count follows from Lemma~\ref{lem:rank-path}, since these additional operations are linear in the lengths of the blocks used.
\end{proof}

\section{Proof of the endpoint theorem}\label{sec:endpoint-proof}

\paragraph{Necessity.}
Let $v_0=a,\ldots,v_{n-1}=b$ be a graceful permutation, with $n\ge2$, and write $q=\lfloor n/2\rfloor$. Since
\[
 \sum_{i=1}^{n-1}|v_i-v_{i-1}|=\frac{n(n-1)}2
 \equiv b-a\pmod 2,
\]
the parity condition follows. Put $p=(n-1)/2$. The triangle inequality, summed over all adjacent pairs, gives
\[
 |a-p|+|b-p|
 \le 2\sum_{j=0}^{n-1}|j-p|-\frac{n(n-1)}2
 =q.
\]
The left side is $\max\{|a-b|,|a+b-(n-1)|\}$. Thus $1\le|a-b|\le q$ (the endpoints are distinct), and $n-1-q\le a+b\le n-1+q$. For odd $n$, this is the required sum interval. For $n=2q$, the two extreme sums $q-1$ and $3q-1$ are excluded by $a+b\equiv q\pmod 2$, giving $q\le a+b\le3q-2$.

\subsection{Inductive framework}

For sufficiency, we use strong induction on $n$. The singleton and the cases $2\le n\le20$ are established by the finite certificates in Section~\ref{sec:seed-table}. From now on $n\ge21$. We construct one or two alternating paths from the extreme available labels, sometimes setting aside one or two additional labels, and apply the induction hypothesis to the remaining consecutive interval.

Let $P(m,d)$ denote the alternating rank word of length $m$ and first rank $d$ supplied by Lemma~\ref{lem:rank-path}. If $[L,U]$ is an interval of unused labels and $1\le m\le U-L+1$, map the rank at an even index to $L+i$ and the rank at an odd index to $U-i$, where $i$ is the rank value. This uses the smallest $\lceil m/2\rceil$ and largest $\lfloor m/2\rfloor$ labels of the interval, with internal differences
\begin{equation}\label{ep:rank-diffs}
 U-L-m+2,\ldots,U-L.
\end{equation}
Here and below a sequence of differences with lower endpoint exceeding its upper endpoint is empty. The alternating path can also be read in reverse order. Its terminal rank before any reversal is $\lfloor(m-1)/2\rfloor-d$.

We denote the residual path by $C$. If its interval is $[L,L+c-1]$, we write its desired endpoints as $L+x,L+y$, and put $Q=\lfloor c/2\rfloor$. Once all differences outside $C$ (including its joining edges) have been prescribed exactly once as $c,c+1,\ldots,n-1$, the endpoint parity condition on $C$ follows automatically: the sum of all signed increments along the full word is $b-a$, and reducing modulo two makes the signs immaterial. Subtracting the prescribed external sum gives $y-x\equiv c(c-1)/2\equiv Q\pmod2$. It therefore suffices to verify
\begin{equation}\label{ep:residual}
 |x-y|\le Q,\qquad Q\le x+y\le 2(c-1)-Q,
 \qquad x\ne y\text{ if }c>1.
\end{equation}
The first two inequalities imply $0\le x,y\le c-1$ by adding and subtracting them. When $c=1$, they force $x=y=0$. In particular the pairs $(0,Q)$ and $(c-1-Q,c-1)$ are always permitted. For notation, if a residual path is prescribed by local endpoints we add $L$ to its inductively supplied labels before concatenation.

\subsection{Parameters and partition of cases}

Reversing the permutation exchanges its endpoints, while complementing every label replaces $v$ by $n-1-v$. These operations permit us to assume
\[
 a<b,\qquad a+b\le n-1.
\]
Write $z=\min(b,n-1-b)$, and call the endpoint $b$ \emph{low} if $b=z$, \emph{high} otherwise. Define
\[
 \lambda=\begin{cases}q&\text{if $b$ is low},\\ n-1-q&\text{if $b$ is high},\end{cases}
 \qquad e=n-2\lambda,
 \qquad h=\frac{a+z-\lambda}{2},\quad s=\lambda-z,\quad r=z-a.
\]
These last three quantities are nonnegative integers. Indeed $a\le z$ by normalization; $z\le\lambda$ follows from $b\le\lfloor(n-1)/2\rfloor$ in the low case and $b>(n-1)/2$ in the high case. For low $b$, nonnegativity and integrality of $h$ follow respectively from the endpoint sum bound and parity. For high $b$, $a+z-\lambda=q-(b-a)$, so the difference bound and parity apply instead. The definitions yield
\begin{equation}\label{ep:parameters}
 \boxed{\ n=4h+4s+2r+e,\quad a=2h+s,\quad
 z=2h+s+r,\quad \lambda=2h+2s+r.\ }
\end{equation}
In the low case, $e\in\{0,1\}$, $r\ge1$, and $e=0$ implies $s\ge1$. In the high case, $e\in\{1,2\}$, and $e=1$ implies $s\ge1$. In fact $e=0$ means $n$ is even and $z\le q-1$ in the low case; $e=1$ in the high case means $n$ is odd and $z\le q-1$.

Use the first applicable row:
\[
\begin{array}{@{}ll@{}}
\text{Condition}&\text{Order of pieces}\\\hline
 h<r&\text{one alternating prefix, then }C\\
 b\text{ high and }\big(h=s+e-1\text{ or }(r=0,\ h\ge s+e-1)\big)&A,O,C\\
 h\ge s+e&A,O,C\\
 \text{otherwise}&A,C,O,B.
\end{array}
\]
The last row is treated after the first three. The two pieces $A$ and $O$ will be alternating paths, and $B$ will contain one or two terminal labels.

\subsection[An alternating prefix: h < r]{An alternating prefix: $h<r$}

In the first row, try an alternating prefix $P(k,a)$ on $[0,n-1]$ with $k=2a+1$, then with $k=2a+2$. Both words exist by Lemma~\ref{lem:rank-path}; the forbidden equality $k=4a+1$ in the first choice occurs only for $a=0$, which is allowed. Let $c=n-k$ and $L=\lceil k/2\rceil$. The prefix covers differences $c+1,\ldots,n-1$. For even $k$, the last label of the prefix is $n-k/2+a$, so starting $C$ at $L+a$ gives joining difference $c$. The local endpoints of $C$ are $(a,b-k/2)$. For odd $k$, the last prefix label is $(k-1)/2-a$. Start $C$ with the local label $c-1-a$, and end at $b-L$. These endpoints can be obtained by complementing an inductive solution with local endpoints $(a,n-1-b-\lfloor k/2\rfloor)$. The joining difference is again $c$. Thus in both cases it suffices to check \eqref{ep:residual} for the indicated pair $(a,y)$ (before local complementation in the odd case).

Set $d=r-h-1\ge0$. For each trial the four slacks of the two inequalities in \eqref{ep:residual}, divided by two, are displayed in Table~\ref{tab:prefix}. Every entry is nonnegative by the parameter ranges. Also $c>0$: this follows from $r\ge1$ and $2s+e\ge1$, the latter being automatic in either endpoint type.
\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}cccccccc@{}}
\hline
$b$&$k-2a$&$c$&$y$&
$\frac{Q-a+y}{2}$&$\frac{Q+a-y}{2}$&
$\frac{a+y-Q}{2}$&$\frac{2c-2-Q-a-y}{2}$\\
\hline
low&1&$2s+2r+e-1$&$2s+r+e-1$&$s+d+e$&$h$&$h+s$&$d$\\
low&2&$2s+2r+e-2$&$r-1$&$d$&$s+h$&$h$&$s+d+e-1$\\
high&1&$2s+2r+e-1$&$r$&$d+1$&$s+h$&$h$&$s+d+e-1$\\
high&2&$2s+2r+e-2$&$2s+r+e-2$&$s+d+e-1$&$h$&$h+s$&$d$\\
\hline
\end{tabular}
\caption{Direct-prefix residual endpoints and inequality slacks, where $Q=\lfloor c/2\rfloor$.}\label{tab:prefix}
\end{table}

If both trials give $a=y$, the low case would force $2s+e=0$, which is impossible. In the high case both equalities force $2s+e=2$, hence $s=0$, $e=2$, $r=2h$. Here $n=8h+2$, $a=2h$, $b=4h+1$. Use $k=2a+3=4h+3$ instead. This rank word exists: $h\ge1$ and $4h+3\ne8h+1$. The residual length is $4h-1$ with endpoints $2h,2h-1$ before complementation, satisfying \eqref{ep:residual} since $Q=2h-1$. As the joining difference is still $c$, this completes the first row.

\subsection{Two alternating pieces}

For the remaining rows $h\ge r$. We introduce a construction used in all of them. Choose $\eta\in\{0,1\}$ and integers $\ell,Z,w$ satisfying
\begin{equation}\label{ep:outside-setup}
 1\le\ell\le a<Z,\qquad 0\le w<\ell,\qquad n-2Z+\eta\ge1.
\end{equation}
The outer piece $O$ uses the smallest and largest $\ell$ labels of $[0,n-1]$ via $P(2\ell,w)$; its low and high endpoints are $w$ and $n-\ell+w$, respectively, and its internal differences are $n-2\ell+1,\ldots,n-1$. Choose its orientation as needed.

Construct the initial piece $A$ on $[\ell,n-1-\ell]$ using the rank word $P(2(Z-\ell)-\eta,a-\ell)$. Its first label is $a$. For $\eta=1$, the only additional feasibility restriction is that $2(a-\ell)=Z-\ell-1>0$ must not hold. By the terminal-rank formula, the last label $A_*$ and the interval of labels remaining after $A$ and $O$ are
\begin{equation}\label{ep:outside-endpoint}
 A_*=\begin{cases}
 n-Z+a-\ell,&\eta=0,\\
 \ell+Z-1-a,&\eta=1,
 \end{cases}
 \qquad [Z,n-1-Z+\eta].
\end{equation}
The two pieces have used exactly $Z$ low labels and $Z-\eta$ high labels; their internal differences are $n-2Z+\eta+1,\ldots,n-2\ell-1$ for $A$ and $n-2\ell+1,\ldots,n-1$ for $O$, by \eqref{ep:rank-diffs}.

In this subsection we concatenate $A,O,C$, so $L=Z$ and $c=n-2Z+\eta$. To complete the difference set it suffices to make the joining edge from $A$ to $O$ have length $c$, and that from $O$ to $C$ have length $n-2\ell$. The following two cases give the required parameters.

\paragraph{A high-end boundary construction.}
Suppose $b$ is high and either $h=s+e-1$ or $r=0$ and $h\ge s+e-1$. Set
\[
 \eta=1,\quad Z=z+1,\quad \ell=h+2s+e-1,\quad w=h+r.
\]
Then $Z>a$ and $a-\ell=h-s-e+1\ge0$. Either $a-\ell=0$ or (when $r=0$) it equals $Z-\ell-1$; in particular the forbidden positive midpoint rank does not occur. Further,
\[
 \ell-w=2s+e-1-r>0.
\]
For $r=0$ this is positive by the high-end parameter ranges. For $r>0$, the case hypotheses imply $r\le h=s+e-1$, so the difference is at least $s$. If $s=0$, then $e=2$, $h=1$, $r\le1$, and $n\le8$, which is excluded. Thus $0\le w<\ell$ and \eqref{ep:outside-setup} holds since $c=2s+e-1>0$.

Orient $O$ from low to high. Substitution into \eqref{ep:outside-endpoint} gives $A_*-w=c$. Start $C$ at $w+\ell$, making the edge from the high endpoint $n-\ell+w$ of $O$ have length $n-2\ell$, and end it at $b$. Its local endpoints are
\[
 x=s+e-2,\qquad y=2s+e-2=c-1.
\]
Because $x=c-1-\lfloor c/2\rfloor$, the residual satisfies \eqref{ep:residual} and the induction hypothesis applies.

\paragraph{The case $h\ge s+e$.}
Assume the preceding case has not applied, so $r\ge1$. Put $u_0=\max(1,r-h+s+e)$. In the high case only, if
$u_0=r-s-\lfloor e/2\rfloor$, put $u=u_0+1$; otherwise put $u=u_0$. Set
\[
 \eta=0,\quad Z=a+u,\quad \ell=n-Z-(h+s+r),\quad
 w=n+a-3Z=2s+2r+e-3u.
\]
Since $h\ge s+e$, we have $1\le u_0\le r$. Any adjustment still leaves $u\le r$, because $s+\lfloor e/2\rfloor\ge1$ in the high case. The inequality $u\ge r-h+s+e$ implies $\ell\le a$, while
\[
 \ell-w=h-r+2u>0.
\]
To establish $w\ge0$, first use $u_0$ in place of $u$ and denote the resulting value by $w_0$. If $u_0=1$, then $w_0=2s+2r+e-3\ge0$ since $r\ge1$ and $2s+e\ge1$; otherwise
\[
 w_0=3h-s-r-2e\ge h-e\ge0
\]
using $r\le h$ and $h\ge s+e$. If an adjustment is made we need $w_0\ge3$. With $d=\lfloor e/2\rfloor$ we have $r=u_0+s+d$. For $u_0=1$, this gives $w_0=4s+e+2d-1\ge3$. For $u_0>1$, we have $h=2s+e+d$, whence $w_0=5s+e+3d-r\ge3s+2d$. This is at least three unless $s=0$, in which case $e=2$, $h=3$, $r\le3$, and $n\le20$, excluded. Thus $w=w_0$ or $w_0-3$ is nonnegative.

We have $1\le\ell\le a<Z\le z$, $0\le w<\ell$, and $c=n-2Z\ge n-2z>0$ (for low $b$ and even $n$, $z\le q-1$; in all other cases $2z<n$). Consequently \eqref{ep:outside-setup} holds. Orient $O$ from high to low. The first joining difference is $n-\ell+w-A_*=c$. Start $C$ at $w+n-2\ell$ to make the second joining difference $n-2\ell$, and end it at $b$. Its local endpoints are
\[
 x=z+\lambda-2Z,\qquad y=b-Z.
\]
Both lie in $[0,c-1]$: for $x$, use $Z\le z\le\lambda$ and $z+\lambda\le n-1$; for $y$, use $Z\le \min(b,n-1-b)$. If $b$ is low, $x-y=q-Z=Q$. Thus the difference bound is attained and the sum bounds follow from the endpoints being in the interval. The endpoints are distinct unless $c=1$.
If $b$ is high, substitution gives $x+y=2(c-1)-Q$. The range of the endpoints now gives $|x-y|\le Q$. Equality $x=y$ would mean $Z=2z-q$, or equivalently $u=r-s-\lfloor e/2\rfloor$; this equality was precisely the one avoided by the adjustment. Hence \eqref{ep:residual} holds in either case, and the induction hypothesis supplies $C$.

\subsection{The four-piece construction}
\label{sec:four-piece}
It remains to treat the normalized parameters with $h\ge r$ that
were not covered by the preceding cases. In the low-end case,
$h\le s+e-1$; in the high-end case, $h\le s+e-2$. We use the order
\[
                         A\,C\,O\,B.
\]
The alternating pieces $A$ and $O$ are as defined in \eqref{ep:outside-setup} and \eqref{ep:outside-endpoint}, and $B$ has
length $j\in\{1,2\}$. If $j=1$, then $B=(b)$; if $j=2$, let $B$
consist of the two ends of the remaining interval
$[Z,n-1-Z+\eta]$, in the order that ends at $b$.
The piece $C$ occupies the interval $[L,L+c-1]$, where
\[
 c=n-2Z+\eta-j,\qquad
 L=Z+\mathbf{1}_{\{\text{low-end case or }j=2\}}.
\]
Here the indicator is one when its stated condition holds and zero
otherwise.

We prescribe the three successive joining differences to be
$c,c+j,n-2\ell$. When $j=2$, the internal difference of $B$ is $c+1$.
Indeed, the internal differences in $A$ comprise the interval
$[c+j+1,n-2\ell-1]$, and those in $O$ comprise
$[n-2\ell+1,n-1]$, with empty intervals interpreted in the usual way.
Thus the construction leaves exactly the differences from $1$ to $c-1$
for $C$.

For clarity, write $(x,y)$ for the local endpoints of $C$.
According to the first entry of $B$, choose the orientation, starting
rank $w$ and target local endpoint $y$ in the following way:
\[
\begin{array}{c|c|c|c}
\text{first entry of }B&\text{first end of }O&w&y\\ \hline
Z&\text{low}&Z-\ell&w+c+j-L\\
n-1-Z+\eta&\text{high}&2\ell-Z+\eta-1&
 n-\ell+w-c-j-L
\end{array}
\]
The final joining difference is $n-2\ell$: in the first row, the
last entry of $O$ is $n-\ell+w$ and its difference from $Z$ is
$n-2\ell$; in the second row, the last entry of $O$ is $w$ and its
difference from $n-1-Z+\eta$ is again $n-2\ell$.
The formulas for $y$ ensure that the difference from $L+y$ to the
first entry of $O$ is $c+j$. For the remaining join, set
\[
                  x=A_*+(2\eta-1)c-L .
\]
This ensures that the difference from $A_*$ to $L+x$ is $c$.

Define $D=2\ell-z$. Unless explicitly specified otherwise, let $D$
be the least positive integer congruent to $z$ modulo two; thus
$D=1$ or $2$. In each of the low- and high-end groups, use the first
applicable row of Table~\ref{tab:four-parameters}.
The adjustments in the last column replace the default value of $D$.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{c|l|c|c|c|l}
Case&Additional condition&$\eta$&$Z$&$j$&Choice of $D$\\ \hline
L3&$h=s=r$&1&$z$&2&$D=0$\\
L2&$2h=s+e-1$&0&$z$&2&Add $2$ if $r+D=3$\\
L1&otherwise&0&$z$&1&Default\\ \hline
H1&$r>0$&0&$z$&1&Add $2$ if $r+D=2$\\
H3&$2h=s+e-2$&1&$z+1$&2&$2$ if $z$ even; $5$ otherwise\\
H2&otherwise&1&$z+1$&1&Default
\end{tabular}
\caption{Parameters for the four-piece construction. The L and H rows
apply to the low- and high-end cases, respectively.}
\label{tab:four-parameters}
\end{table}

In every L row, $b=Z$; in every H row, $b=n-1-Z+\eta$.
In H2 and H3, $a=z$ because $r=0$. In L3,
$e=1$, $n=10h+1$, $a=3h$ and $z=4h$. In L2 and H3, respectively,
$s=2h-e+1$ and $s=2h-e+2$.
Substituting the choices of Table~\ref{tab:four-parameters} into
the formulas for $c,x,y$ gives Table~\ref{tab:four-endpoints}.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{c|c|c|c|c|c}
Case&$c$&$x$&$y$&$x+y$&$x-y$\\ \hline
L3&$2h$&$h-2$&$2h-2$&$3h-4$&$-h$\\
L2&$2s+e-2=a-1$&$a-\ell+1$&$\ell-2$&$c$&$3-r-D$\\
L1&$2s+e-1$&$a-\ell$&$c-\ell$&$c-r-D$&$2h-s-e+1$\\
H1&$2s+e-1$&$a-\ell+1$&$\ell-1$&$a$&$2-r-D$\\
H3&$2s+e-3=z-1$&$\ell-3$&$z-\ell$&$c-2$&$D-3$\\
H2&$2s+e-2$&$\ell+c-z-1$&$\ell-1$&$c+D-2$&$s+e-2-2h$
\end{tabular}
\caption{Local endpoints of the remaining piece $C$.}
\label{tab:four-endpoints}
\end{table}

\subsection{Verification of the four-piece construction}
\label{sec:four-check}
We verify separately the existence of the alternating pieces and the
admissibility of $C$.
In all the remaining cases, $r\le h\le s$. Consequently,
$n=4h+4s+2r+e\ge21$ implies $s\ge2$.
In L2 and H3, the respective identities $s=2h-e+1$ and
$s=2h-e+2$ would imply $n\le18$ if $h\le1$.
Thus $h\ge2$ and $s\ge4$ in these rows. In L3, $n=10h+1\ge21$
also implies $h\ge2$.

First consider the alternating pieces.
We have $a-r=2h+s-r\ge h+s$, which implies $D\le a-r$:
the default $D$ is at most two; L2 and H3 have $D\le4$ and $D\le5$,
respectively, while in H1 the adjusted $D$ is at most three, and
$h\ge1$. In L3 we take $D=0$. Since $z>0$ in every row and
$2\ell=z+D$, these bounds give $1\le\ell\le a$. Also $a<Z$:
the L rows and H1 have $r>0$ and $Z=z$, and H2 and H3 have
$Z=a+1$.
Thus the first rank $a-\ell$ is nonnegative and within its row.
In H2 and H3, it is exactly the largest rank in its row, since
$Z=a+1$. In L3, it equals $h$, whereas its row maximum equals
$2h-1$. These observations exclude the forbidden case for all
odd-length alternating pieces $A$ (an equal nonzero starting and
ending rank in the same row).
For L1 and H3, the rank for $O$ is $w=Z-\ell$; it lies in
$[0,\ell-1]$ because $D>0$ and $D>1$, respectively.
For L3, $w=0$. In the other three rows, $w=D-1$; the bound
$D\le a-r\le z$ gives $0\le w<\ell$. Both alternating pieces
therefore exist.

We next check the inequalities in \eqref{ep:residual} for the local endpoints
of $C$, with $Q=\lfloor c/2\rfloor$, namely
\[
      |x-y|\le Q,\qquad Q\le x+y\le 2(c-1)-Q.
\]
The ranks of $A$ and $O$ and the construction of $B$ account for
all other positions and differences. Their joining differences
were fixed above. Hence the parity condition for $C$ follows
from the parity argument already given. It remains to ensure its
length is positive and its endpoints are distinct. In fact $c>1$
in all six rows.

\begin{description}
\item[L3.] Here $Q=h$, the absolute endpoint difference is $h$,
and the endpoint sum is $3h-4$, which belongs to $[h,3h-2]$
because $h\ge2$.

\item[L2.] We have $Q=s-1$ and endpoint sum $c$, which lies in
$[Q,2(c-1)-Q]$ since $s\ge4$.
After the stated adjustment, $1\le |3-r-D|\le\max(2,r)$:
without adjustment, $r+D\ne3$, and if an adjustment occurs
the resulting difference has absolute value two.
Since $r\le h=(s+e-1)/2\le s-1$ and $s\ge4$, this bound is at
most $Q$.

\item[L1.] Here $Q=s+e-1\ge h$, and therefore
$|x-y|=|2h-Q|\le Q$. Equality of the endpoints was excluded by the
earlier L2 row.
We also have $s\ge h\ge r$. Equality $s=r$ was taken care of by
L3; if $s=r+1$, the relation $z=2h+s+r$ yields odd $z$ and
therefore $D=1$. Thus $s\ge r+D$ in either case.
This gives $c-r-D\ge Q$, while $r,D\ge1$ give
$c-r-D\le c-2\le2(c-1)-Q$.

\item[H1.] We have $Q=s$.
The endpoint sum $a=2h+s$ belongs to $[s,3s+2e-4]$ because
$h\le s+e-2$. The right-hand endpoint equals $2(c-1)-Q$.
After the adjustment, $1\le |2-r-D|\le\max(2,r)$,
which is at most $s$ since $s\ge2$ and $r\le s$.

\item[H3.] We have $c=z-1\ge7$: for $e=1$ the identity
$s=2h+1$ gives $c\ge8$, and for $e=2$ the identity $s=2h$
gives $c\ge7$. The sum $c-2$ lies in the required interval,
and the absolute difference $|D-3|$ is one or two.

\item[H2.] Here $Q=s+e-2\ge h$, hence
$|x-y|=|Q-2h|\le Q$, and equality of the endpoints was excluded
by H3. The endpoint sum is $c-1$ or $c$.
In this row $s\ge3$, since $s=2$ together with $r=0$ and $h\le s$
would imply $n=4h+4s+e\le18$.
Therefore $c\ge5$, and both possible sums lie in
$[Q,2(c-1)-Q]$.
\end{description}

In each of the six rows, $c<n$ because the nonempty pieces $A$,
$O$, and $B$ use the other labels.
All the necessary inequalities and the parity condition for $C$
therefore hold, and its local endpoints belong to $[0,c-1]$.
By strong induction, $C$ can be filled by a graceful permutation
of that interval, translated by $L$.
The preceding case constructions together with these six rows
exhaust the normalized parameters for $n\ge21$. This completes the
induction step.

\subsection{Initial cases and complexity}
\label{sec:initial-complexity}
The initial cases $n\le20$ are certified by a list of $206$
explicit graceful permutations in Appendix~\ref{sec:seed-table}.
Reversal and taking the complement of every label preserve
gracefulness, so those representatives suffice to cover all $771$
admissible ordered endpoint pairs, including the unique pair for
$n=1$. Checking this finite certificate requires only a comparison
of label sets and difference sets and a finite enumeration of the
admissible pairs; it does not call the inductive construction.
The base and induction step establish the result for all $n$.

For the stated running time, the construction can keep a single
strictly shorter unresolved interval $C$ at each step. Allocate a
global output array of length $n$. Track an affine map of slope
$+1$ or $-1$ from positions in the current interval to global
positions, and another such affine map from local labels to global
labels. Reversal and complementation update these maps in constant
time. When descending to a new $C$, translation of the local label
interval and the offset of its positions again require only constant
time. Each completed nonrecursive piece is written immediately into
its final positions in the array. No already written label is moved.

Computing the parameters and choosing the case uses a constant
number of integer operations per induction step.
The alternating-rank routine in Lemma~\ref{lem:rank} can likewise output a length-$m$ piece
in $O(m)$ integer operations by maintaining the two rank offsets,
an orientation and an output pointer; any recursive splits assign
disjoint positions. In the exceptional split of length $6d+3$,
the auxiliary prefix has even length $2d+4$; row complementation, if needed, reduces its first
rank to one, and it can be constructed in time proportional to its
length without further exceptional splits. Thus the cost of all
alternating pieces is proportional to the total number of labels
they output. Since each nonterminal step fixes at least one new
position and the fixed pieces are disjoint, the entire algorithm
takes $O(n)$ integer operations and uses $O(n)$ words for its output
and auxiliary storage.

The supplied Python implementation uses this iterative scheme.
An independent direct check of a completed word verifies its length,
its specified first and last terms, its set of labels and its set
of absolute consecutive differences. Such checks of large instances
provide implementation tests, not an additional assumption in the
inductive proof.

\subsection{A worked example of the four-block construction}
Take \(n=25\), \(a=7\) and \(b=15\). Here \(q=12\), the endpoint
conditions hold, and the normalized parameters are
\((h,s,r,e)=(2,3,2,1)\). 

This is row H1 of the four-block construction, with \(D=1\),
\(\ell=5\), \(Z=9\), \(\eta=0\), and \(j=1\). Thus the remaining
interval is \([9,14]\) and its local endpoints are \(3,4\).
One output, written in its four constituent blocks, is
\[
\begin{array}{c@{\qquad}l}
A & (7,17,8,16,5,19,6,18)\\
C & (12,10,11,14,9,13)\\
O & (20,4,21,3,22,2,23,1,24,0)\\
B & (15).
\end{array}
\]
The internal differences of \(A,C,O\) fill \([8,14]\), \([1,5]\),
and \([16,24]\), respectively. The joining differences are \(6,7,15\),
so that every difference in \([1,24]\) appears exactly once.

\section{Prescribed zeros on equal-legged spiders}\label{sec:spiders}

Let \(S(k,t)\) be the tree formed by identifying one endpoint of each of \(k\) otherwise disjoint paths of \(t\) edges, where \(k,t\geq1\). We call the identified vertex the centre \(C\). A \emph{graceful labelling} of a tree with \(m\) edges is a bijection from its vertices to \([0,m]\) such that the edge differences are precisely \([1,m]\). An \emph{\(\alpha\)-labelling} is a graceful labelling admitting a threshold with every edge joining a label below the threshold to a label at or above it.

\begin{theorem}\label{thm:spider-zero}\label{thm:spider}
For every vertex \(u\) of \(S(k,t)\), there is a graceful labelling \(f\) with \(f(u)=0\). Such a labelling can be constructed using \(O(kt)\) integer operations.
\end{theorem}

Our construction uses an \(\alpha\)-labelled path along one or two legs and inserts the remaining legs in the gap between its two rows. To do so we first prove an insertion lemma for repeated copies of a rooted tree.

\begin{lemma}\label{lem:rooted-insertion}
Suppose a tree \(H\) with \(b\) edges has an \(\alpha\)-labelling with low row \([0,p-1]\) and high row \([p,b]\). Let a distinguished vertex \(C\) in the low row have label \(p-1-a\). Suppose a rooted tree \(F\) on \(t\geq1\) vertices has a graceful labelling \(g\) in which the root has label \(a\). Form a new tree from \(H\) by attaching \(z\geq0\) disjoint copies of \(F\) to \(C\), using one edge from \(C\) to the root of each copy. Then the new tree is graceful. When \(b\geq1\), the vertices originally labelled \(0\) and \(b\) receive respectively the new extreme labels \(0\) and \(b+zt\).

The same construction holds when \(H\) consists of a single vertex, taking \(b=0\), \(p=1\), and \(a=0\); that vertex retains label zero.
\end{lemma}

\begin{proof}
The case \(z=0\) is immediate. Otherwise increase all the old labels in the high row by \(zt\) and leave the low row unchanged. The old edge differences now occupy \([zt+1,zt+b]\).

Index the new copies by \(i\in[0,z-1]\). For a vertex \(v\) of the original rooted tree \(F\), define
\[
\begin{aligned}
 j_i(v)&=
 \begin{cases}
 i,&\text{if the distance from the root to }v\text{ is even},\\
 z-1-i,&\text{otherwise},
 \end{cases}\\
 f_i(v)&=p-1+t(j_i(v)+1)-g(v).
\end{aligned}
\]
For each fixed vertex \(v\), the indices \(j_i(v)\) run bijectively through \([0,z-1]\) as \(i\) varies. Since \(g\) is a bijection, the labels of all the copies are precisely \([p,p+zt-1]\), without repetition. Each attachment edge has difference \(t(i+1)\), so these supply all the positive multiples of \(t\) up to \(zt\).

For \(i<z-1-i\), put \(w=z-1-2i\). Every edge of \(F\) joins vertices of opposite distance parity. Thus the two instances of an edge whose original difference is \(d\in[1,t-1]\), one in copy \(i\) and the other in copy \(z-1-i\), have differences \(tw-d\) and \(tw+d\), in some order. Both are positive. As \(d\) ranges through \([1,t-1]\), these give all nonmultiples of \(t\) in the open interval \(((w-1)t,(w+1)t)\). As \(i\) varies over the paired copies, \(w\) decreases from \(z-1\) by steps of two, ending at \(1\) or \(2\). These intervals are disjoint and cover all the required nonmultiples, except for \([1,t-1]\) when \(z\) is odd. In that case the middle copy supplies precisely those differences because the two choices of its index coincide. This proves that the new edges supply \([1,zt]\), completing the labelling. In the nontrivial case the old extremal vertices lie in distinct rows and retain the extremal labels stated above. In the singleton case there are no old edges and its low label is unchanged.
\end{proof}

\begin{lemma}\label{lem:spider-outer}
For integers \(t\geq1\) and \(0\leq h<t\), there exists an alternating rank sequence of length \(2t+1\) such that \(r_h=0\) and the rank \(r_t\) is at most \(t-1\) below the maximum rank in its row. The sequence is constructible in \(O(t)\) integer operations.
\end{lemma}

\begin{proof}
Let \(D_\ell\) denote the reversed basic rank sequence
\[
 D_\ell=\left(\left\lfloor\frac{\ell-1-i}{2}\right\rfloor\right)_{i=0}^{\ell-1}.
\]
Put \(\ell=h+1\) and \(d=\lfloor h/2\rfloor\). The sequence \(D_\ell\) starts at rank \(d\) and ends at rank zero. The remaining length \(2t-h\) is at least \(h+2\). If Lemma~\ref{lem:rank-path} applies, concatenate \(D_\ell\) and \(P(2t-h,d)\) by the construction of Section~\ref{sec:ranks}.

Otherwise \(d>0\) and \(2t-h=4d+1\). Parity forces \(h=2d+1\) and consequently \(t=3d+1\). If \(d\geq2\), extend the first block to \(\ell=h+2\) and concatenate \(D_\ell\) with \(P(4d,d+1)\); here \(2(d+1)<4d\), so Lemma~\ref{lem:rank-path} applies. The last two entries of \(D_\ell\) are zero, and the entry at index \(h\) remains zero. If \(d=1\), the parameters are \((t,h)=(4,3)\). Use instead the explicit sequence
\[
             3,1,0,0,2,3,4,2,1.
\]
Its even and odd rows contain exactly \([0,4]\) and \([0,3]\), and its consecutive sums are \(4,1,0,2,5,7,6,3\).

If \(t\) is odd, its index is in the row of size \(t\), whose maximum rank is \(t-1\). If \(t\) is even, the maximum is \(t\) and it suffices to prove \(r_t\geq1\). In the first concatenation the first block ends at index \(h<t\); in the second it ends at \(h+1=2d+2<3d+1=t\). In both cases index \(t\) belongs to the appended block and is increased by at least one, because the old block already contains index zero in the even row. In the explicit case the rank at index \(t=4\) is two. The claimed bound follows. The operation count follows from Lemma~\ref{lem:rank-path}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spider-zero}]
First suppose \(u=C\). Apply the singleton form of Lemma~\ref{lem:rooted-insertion} to \(z=k\) copies of a path on \(t\) vertices, rooted at one endpoint. Use the graceful permutation \(A(t,0)\) from Lemma~\ref{lem:first-term}. The centre retains label zero.

Suppose next that \(k\geq2\) and \(u\neq C\). The leg containing \(u\), together with any other leg, forms a path of length \(2t\). Traverse it from the leaf of the leg containing \(u\), through the centre, to the other leaf. The index of \(u\) is
\[
    h=t-\operatorname{dist}(C,u), \qquad 0\leq h<t,
\]
while the index of \(C\) is \(t\). Apply Lemma~\ref{lem:spider-outer} and choose the row containing \(C\) to be the low row of the resulting \(\alpha\)-labelling. As \(r_h=0\), the target vertex \(u\) has an extreme label. Let \(a\) be the difference between the maximum rank of the low row and the rank at \(C\). Then \(0\leq a<t\). Use Lemma~\ref{lem:rooted-insertion} to attach the remaining \(z=k-2\) legs, with underlying rooted path on \(t\) vertices labelled by \(A(t,a)\) from Lemma~\ref{lem:first-term}. The target keeps an extreme label; if it is the maximum label \(kt\), complement every label to obtain zero at \(u\).

Finally suppose \(k=1\) and \(u\neq C\). Starting at the endpoint of the path nearest to \(u\), traverse to \(u\); write \(h\) for the number of traversed edges, so \(h\leq t/2\). Label this initial path using \(D_{h+1}\), choosing the row containing \(u\) to be the low row. The rank at \(u\) is zero, and the maximum rank in its row is \(\lfloor h/2\rfloor<t-h\). Apply Lemma~\ref{lem:rooted-insertion} at \(u\) to one copy of a rooted path of \(t-h\) vertices, with first label \(\lfloor h/2\rfloor\), available by Lemma~\ref{lem:first-term}. The case \(h=0\) is the singleton form of the insertion lemma. The target label is zero.

All cases construct their initial path and one rooted pattern in \(O(t)\) integer operations and extend the labelling using a constant number of integer operations per additional vertex. This gives the asserted \(O(kt)\) bound.
\end{proof}

\begin{corollary}\label{cor:spider-leaves}
Let any number of new leaves be attached to a prescribed vertex of an equal-legged spider. The resulting tree has a graceful labelling in which that vertex is labelled zero.
\end{corollary}
\begin{proof}
Label the original spider with zero at the prescribed vertex by Theorem~\ref{thm:spider-zero}. Assign the consecutive new largest labels to its new neighbours. The new attachment edges have exactly those labels as their differences.
\end{proof}

\paragraph{Computational check.}
The accompanying file \texttt{regular\_zero.py} implements the above construction. Its vertex order has the centre at index zero, and leg \(i\) (for \(0\leq i<k\)) occupies indices \(it+1,\ldots,it+t\). The routine \texttt{regular\_zero(k,t,v)} gives a labelling in this order with zero at vertex \(v\). An independent check within the script recomputes all vertex labels and all differences directly from the edge set. The supplied test driver checks 10,440 one-endpoint permutations for \(n\leq144\), 16,290 outer paths for \(t\leq180\), every prescribed vertex for \(1\leq k\leq9\) and \(1\leq t\leq35\) (28,665 cases), and 506 larger or randomly chosen instances (up to 240,441 vertices). These tests are illustrative; the theorem for arbitrary parameters follows from the preceding constructive proof.

% This appendix contains the complete base certificate; it is not an empirical extension of the theorem.
\section{Finite certificate and reproducibility}
\label{sec:computation}

\subsection{The finite base of the induction}
\label{sec:finite-base}
For \(1\le n\le20\), reversal of a word and simultaneous complementation
of its entries by \(n-1\) preserve both gracefulness and the endpoint
criterion.  Hence it suffices to check one representative of every orbit of
admissible ordered endpoint pairs under these two commuting involutions.
For consistency, choose the lexicographically least among
\[
(a,b),\quad (b,a),\quad (n-1-a,n-1-b),\quad (n-1-b,n-1-a).
\]
There are \(771\) admissible ordered pairs in this range (including the
single-vertex case), falling into \(206\) such orbits.  The complete list
of witness words is given in the certificate table.  The witness for \(n=1\) is the one-letter
word \texttt{0}; symbols \texttt{0}--\texttt{9}, \texttt{a}--\texttt{j}
encode the labels \(0,\ldots,19\).  Each word is independent, and its length
and its two end symbols determine \(n,a,b\).

The following finite checking procedure suffices, without calling the
recursive constructor:
\begin{enumerate}
\item Decode each word; check that its sorted entries are \(0,\ldots,n-1\)
and that its sorted adjacent absolute differences are \(1,\ldots,n-1\).
Check that its ordered endpoint pair is admissible and is the canonical
representative specified above.
\item Collect the triples \((n,a,b)\); check that they are distinct.
Independently enumerate \(1\le n\le20\) and all \(0\le a,b<n\), apply the
necessary inequalities and parity condition (or the singleton condition),
and canonicalize the accepted pairs.
\item Check equality of the two sets of triples.  This is a complete
finite existence certificate, not a comparison of counts alone.
\end{enumerate}
The entire certificate is supplied in machine-readable form as
\texttt{seeds.txt}; the short Python standard-library script
\texttt{check\_certificate.py} performs exactly these checks.
The independent generator \texttt{seeds.py} also regenerates these
witnesses by choosing one edge of each difference, in descending order,
maintaining a cycle-free graph of maximum degree two, and restricting the
two chosen endpoints to degree one.  The checker does not depend on the
generator or on the success of the recursive construction.

\subsection{Implementation checks}
\label{sec:implementation-tests}
The accompanying standard-library Python 3.12 scripts implement the
constructors and independently check actual output words or vertex labels.
The following runs were reproduced, in addition to verification and
regeneration of the certificate.
\begin{center}
\begin{tabular}{@{}p{.74\linewidth}r@{}}
\hline
Check & Successful cases\\
\hline
Admissible ordered endpoint pairs, \(n\le120\) & 147,621\\
Inadmissible endpoint inputs, \(n\le120\) (including out-of-range endpoints) & 465,119\\
Additional endpoint constructions (largest \(n=120,001\)) & 166\\
Alternating-rank words, lengths at most 300 & 22,576\\
One-endpoint graceful permutations, lengths at most 144 & 10,440\\
Two-leg outer rank words, \(t\le180\) & 16,290\\
Spider roots, \(1\le k\le9,\ 1\le t\le35\) & 28,665\\
Additional spider constructions (largest order 240,441) & 506\\
\hline
\end{tabular}
\end{center}
The endpoint constructor's own test driver further checked all \(85,851\)
admissible ordered pairs with \(n\le100\) and \(405\) large/pseudorandom
instances (largest \(n=300,001\)).  A separate edge-set enumeration for
\(n\le17\) exhausts all possible graceful paths by choosing the edges in
descending order of difference, enforcing the degree bounds and excluding
cycles.  Its set of endpoints agrees with the criterion for those orders.
All generated permutations and spider labels were checked directly against
their prescribed endpoints or prescribed zero, their vertex-label set,
and their edge-difference set.

These larger tests are supplementary diagnostics, not part of the proof
of the unbounded theorem. The finite induction base is the exception:
its explicit witnesses in the certificate table give the existence proof for the
finite domain, and it is checked independently of the induction.
The construction itself uses only the finite base and the algebraic
inductive steps. An optional separately transcribed SMT arithmetic
audit is also provided in the source bundle, as an auxiliary check rather
than a formalization of the entire mathematical proof.

\section*{Scope of the results}
The endpoint classification concerns paths; the second theorem concerns
spiders whose legs all have the same length. Neither theorem establishes
the general graceful tree conjecture. The finite certificate in the
appendix proves the base range, while arbitrary sizes follow from the
induction, not from extrapolation of numerical tests.

\section*{Formal verification}
The complete endpoint classification, its equivalence to Gvozdjak's
one-based endpoint criterion, the equal-legged-spider zero-rotatability
theorem, and the attached-leaf corollary have been formalized in Lean~4.
The original formalization comprises 28 modules and 6,388 lines of Lean
source, checked under Lean~4.19.0 (commit \texttt{6caaee842e94}) in a clean
build. The final statements pass \texttt{lean --trust=0 Main.lean};
their only axiomatic dependencies are \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}.
The proof of the base range uses ordinary kernel-checked
\texttt{decide}, with 771 explicit ordered endpoint witnesses, not
\texttt{native\_decide}. The arithmetical cases and inductive composition
for larger orders are proved for arbitrary parameters. A port to Lean~4.37.1 has also been built and checked. The formalization, independent statement file and reproduction instructions are available at
\url{https://github.com/Kinich-11-11/gvozdjak-lean}
(commit \texttt{da89f88ab60968232b580f6693d3e6dc4762b96c}).
A clean-copy local Comparator comparison of the four independent target
statements with the Solution was accepted by both the Lean kernel and
NanoDa; this diagnostic run did not use Comparator's inner sandbox.
An official Palomar registration is not claimed. The formal
statements concern existence and exact vertex and edge-difference
bijections; the asserted time complexity and equivalence to the
Python implementation are not formally verified.

\section*{Declaration of AI-assisted preparation}
OpenAI ChatGPT and multiple AI assistants were used substantially in
editing and translating the supplied draft, mathematical and literature
checks, and constructing the Lean formalization and its verification
scripts. The machine-checked results should be distinguished from
independent expert peer review, which is not claimed here.

\appendix
\section{Explicit certificate for the initial cases}
\label{sec:seed-table}
The following words encode the labels $0$ through $19$ by the
characters \texttt{0123456789abcdefghij}. Each word is one
permutation; its length is $n$. The words are grouped by $n$.
For a word $W$ with endpoints $(a,b)$, the four transformations
$W$, reversal of $W$, complementation of $W$, and reversal of its
complement produce endpoints
\[
  (a,b),\ (b,a),\ (n-1-a,n-1-b),\ (n-1-b,n-1-a).
\]
All four preserve the difference set. For each admissible pair
take the lexicographically least of these four pairs as the
representative. The words below realize exactly these representatives.

A direct way to verify the coverage is to loop over
$1\le n\le20$ and $0\le a,b<n$, retain precisely the pairs
satisfying \eqref{ep:necessary} (and $(0,0)$ for $n=1$),
and reduce them by the preceding rule. The resulting numbers of
representatives for $n=1,\ldots,20$ are respectively
\[
1,1,1,1,2,4,4,4,6,9,9,9,12,16,16,16,20,25,25,25.
\]
The finite verification script accompanying the certificate implements
exactly this check, as well as checking every word's label and
difference sets.

For convenience, the following pseudocode (valid Python, when
\texttt{words} is the list of printed words) checks both the witnesses
and coverage without using either constructor.
\begin{lstlisting}
def canon(n,a,b):
    return min((a,b),(b,a),(n-1-a,n-1-b),(n-1-b,n-1-a))
def ok(n,a,b):
    q=n//2
    if n==1: return a==b==0
    return (1<=abs(a-b)<=q and (a-b-q)%2==0
            and q<=a+b<=2*(n-1)-q)
expected={(n,*canon(n,a,b)) for n in range(1,21)
          for a in range(n) for b in range(n) if ok(n,a,b)}
seen=set()
for word in words:
    w=[int(c,36) for c in word]; n=len(w)
    assert sorted(w)==list(range(n))
    assert sorted(abs(a-b) for a,b in zip(w,w[1:]))==list(range(1,n))
    key=(n,*canon(n,w[0],w[-1]))
    assert key not in seen
    seen.add(key)
assert seen==expected and len(seen)==206
\end{lstlisting}

\begingroup
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{longtable}{@{}r l@{}}
\toprule
$n$ & \textnormal{Certificate words (separated by spaces)}\\
\midrule
\endhead
\bottomrule
\endfoot
1 & \texttt{0}\\
\addlinespace[2pt]
2 & \texttt{01}\\
\addlinespace[2pt]
3 & \texttt{021}\\
\addlinespace[2pt]
4 & \texttt{0312}\\
\addlinespace[2pt]
5 & \texttt{04132 12403}\\
\addlinespace[2pt]
6 & \texttt{051423 140532 132504 214053}\\
\addlinespace[2pt]
7 & \texttt{0615243 1506342 1506324 2605413}\\
\addlinespace[2pt]
8 & \texttt{07162534 15270643 16073425 23516074}\\
\addlinespace[2pt]
9 & \texttt{081726354 162807453 170834625 261708534 253480716}\\
 & \texttt{342617085}\\
\addlinespace[2pt]
10 & \texttt{0918273645 1809362754 1809354726 2718095463 2634908175}\\
 & \texttt{2635490817 3659081724 3490817526 4632718095}\\
\addlinespace[2pt]
11 & \texttt{0a192837465 190a3728564 190a3728546 28190a56473 27368190a45}\\
 & \texttt{28190a54637 36a09182754 354728190a6 436a0918275}\\
\addlinespace[2pt]
12 & \texttt{0b1a29384756 1a0b37492865 1a0b38295647 291a0b568374 291a0b547386}\\
 & \texttt{291a0b564738 38291a0b7465 36b0a1928457 457b0a192836}\\
\addlinespace[2pt]
13 & \texttt{0c1b2a3948576 1b0c384a29675 1b0c392a56847 2a1b0c5769384}\\
 & \texttt{2a1b0c5938746 2a1b0c5763948 392a1b0c74865 386c0b1a29547}\\
 & \texttt{384756c0b1a29 485392a1b0c76 476c0b1a29538 5486392a1b0c7}\\
\addlinespace[2pt]
14 & \texttt{0d1c2b3a495867 1c0d3a2b584976 1c0d3a2b576948 2a394d0c1b7685}\\
 & \texttt{2b1c0d568493a7 2b1c0d58673a49 3a2b1c0d768594 3a2b1c0d794856}\\
 & \texttt{3a2b1c0d756948 3948576d0c1b2a 48d0c1b2a39675 48d0c1b2a39657}\\
 & \texttt{483a2b1c0d7569 593a2b1c0d8746 563a2b1c0d7948 693a2b1c0d8457}\\
\addlinespace[2pt]
15 & \texttt{0e1d2c3b4a59687 1d0e3b2c594a786 1d0e3b2c594a768 2b3a4e0d1c78695}\\
 & \texttt{2c1d0e594a3b867 2c1d0e5867b3a49 3b2c1d0e78695a4 3b2c1d0e75894a6}\\
 & \texttt{3b2c1d0e7a49568 3b2c1d0e768594a 4976a3b2c1d0e85 4a3b2c1d0e95867}\\
 & \texttt{48e0d1c2b3a5769 584a3b2c1d0e976 5769e0d1c2b3a48 6584a3b2c1d0e97}\\
\addlinespace[2pt]
16 & \texttt{0f1e2d3c4b5a6978 1e0f3c2d596b4a87 1e0f3c2d5a4b7869 2d1e0f5a4b3c8796}\\
 & \texttt{2d1e0f5967c3b4a8 2d1e0f59687c3b4a 3c2d1e0f78a4b695 3b4a59c2d1e0f687}\\
 & \texttt{3c2d1e0f768b4a59 3c2d1e0f78695a4b 4b3c2d1e0f95a786 4b3c2d1e0f95a768}\\
 & \texttt{495b3c2d1e0f867a 5a84b3c2d1e0f967 5a7684b3c2d1e0f9 65a79f0e1d2c3b48}\\
\addlinespace[2pt]
17 & \texttt{0g1f2e3d4c5b6a798 1f0g3d2e5a6c4b897 1f0g3d2e5b4c78a69}\\
 & \texttt{2e1f0g5b4c3d897a6 2e1f0g5a69b4c3d78 2e1f0g5b4c3d8796a}\\
 & \texttt{3d2e1f0g798b4c6a5 3c4b58d2e1f0g6a97 3d2e1f0g786a5b4c9}\\
 & \texttt{3d2e1f0g78a596c4b 4c3d2e1f0g978b5a6 4c3d2e1f0g976a5b8}\\
 & \texttt{4c3d2e1f0g9687b5a 4b5a6978g0f1e2d3c 596b4c3d2e1f0ga87}\\
 & \texttt{5ag0f1e2d3c4b7869 5a4c3d2e1f0g9687b 6795ag0f1e2d3c4b8}\\
 & \texttt{6b8759g0f1e2d3c4a 768b4c3d2e1f0ga59}\\
\addlinespace[2pt]
18 & \texttt{0h1g2f3e4d5c6b7a89 1g0h3e2f5c4d7a6b98 1g0h3e2f5c4d798b6a}\\
 & \texttt{2f1g0h5c4d3e89b6a7 2f1g0h5c4d3e87a6b9 2f1g0h5c4d3e897a6b}\\
 & \texttt{3e2f1g0h7a89d4c5b6 3e2f1g0h7a9d4c5b68 3e2f1g0h78d4c5b96a}\\
 & \texttt{3e2f1g0h798b5a6d4c 4d3e2f1g0h98a7b6c5 4d3e2f1g0h9c5b6a87}\\
 & \texttt{4c5b6ad3e2f1g0h879 4d3e2f1g0h96a87c5b 4c5b6a798h0g1f2e3d}\\
 & \texttt{5b897c4d3e2f1g0ha6 5c4d3e2f1g0hb6a798 5b6978c4d3e2f1g0ha}\\
 & \texttt{5b4d3e2f1g0h96a87c 6a5c4d3e2f1g0hb897 6a5c4d3e2f1g0hb879}\\
 & \texttt{6978c4d3e2f1g0ha5b 7bh0g1f2e3d4c5a968 7985c4d3e2f1g0hb6a}\\
 & \texttt{8bh0g1f2e3d4c5a679}\\
\addlinespace[2pt]
19 & \texttt{0i1h2g3f4e5d6c7b8a9 1h0i3f2g5d4e7b6c9a8 1h0i3f2g5d4e7b6c98a}\\
 & \texttt{2g1h0i5d4e3f8a9c6b7 2g1h0i5d4e3f8c6ba79 2g1h0i5d4e3f8a96c7b}\\
 & \texttt{3f2g1h0i7b8a9e4d5c6 3f2g1h0i7ae4d5c6b98 3f2g1h0i798b6c5d4ea}\\
 & \texttt{3f2g1h0i7a6b98e4d5c 4e3f2g1h0i9a8b7c6d5 4e3f2g1h0i98ad5c6b7}\\
 & \texttt{4d5bc7e3f2g1h0i8a69 4e3f2g1h0i9c5d78a6b 4e3f2g1h0i98a7b6c5d}\\
 & \texttt{5c98ai0h1g2f3e4d7b6 5d4e3f2g1h0ib7c69a8 5d4e3f2g1h0ib6c897a}\\
 & \texttt{5b6d4e3f2g1h0ia798c 6c98a5d4e3f2g1h0ib7 6c87a5d4e3f2g1h0ib9}\\
 & \texttt{6c897a5d4e3f2g1h0ib 7bi0h1g2f3e4d5ac698 78c69bi0h1g2f3e4d5a}\\
 & \texttt{87bi0h1g2f3e4d5ac69}\\
\addlinespace[2pt]
20 & \texttt{0j1i2h3g4f5e6d7c8b9a 1i0j3g2h5e4f7b8d6ca9 1i0j3g2h5e4f7c6d9a8b}\\
 & \texttt{2h1i0j5d6c7g3f4ea9b8 2h1i0j5e4f3g89b7c6da 2h1i0j5e4f3g8b9a6d7c}\\
 & \texttt{3f4e5d6j0i1h2ga9b8c7 3g2h1i0j7c6d5e4fb8a9 3g2h1i0j7af4e5d6c89b}\\
 & \texttt{3g2h1i0j7b6c9a8f4e5d 4f3g2h1i0j9ac7b8e5d6 4f3g2h1i0j97c6d5eab8}\\
 & \texttt{4f3g2h1i0j9b87c6d5ea 4f3g2h1i0j98e5d6b7ac 4f3g2h1i0j9a8b7c6d5e}\\
 & \texttt{5e4f3g2h1i0jb8a9d6c7 5e4f3g2h1i0jb7c6da89 5d6c9e4f3g2h1i0ja87b}\\
 & \texttt{5c6e4f3g2h1i0ja7b98d 6b7d5e4f3g2h1i0jc9a8 6cj0i1h2g3f4e5d89b7a}\\
 & \texttt{6a7d89bj0i1h2g3f4e5c 7b6cj0i1h2g3f4e5da89 7a89d5e4f3g2h1i0jc6b}\\
 & \texttt{897b6cj0i1h2g3f4e5da}\\
\addlinespace[2pt]
\end{longtable}
\endgroup


\begin{thebibliography}{99}

\bibitem{gvozdjak2004}
P. Gvozdjak,
\emph{On the Oberwolfach Problem for Cycles with Multiple Lengths},
Ph.D. thesis, Simon Fraser University, Burnaby, 2004.
\url{https://doczz.net/doc/7382055/on-the-oberwolfach-problem-for-cycles-with-multiple}.

\bibitem{zhang2017}
Z. Zhang, Q. Zhang and C. Wang,
On $(a,b;n)$-graceful labeling of path $P_n$,
\emph{Ars Combinatoria} \textbf{132} (2017), 105--119.
\url{https://combinatorialpress.com/ars-articles/volume-132-ars-articles/on-a-b-n-graceful-labeling-of-path-p_n/}.

\bibitem{ollis2020}
M. A. Ollis,
Sequences in dihedral groups with distinct partial products,
\emph{Australasian Journal of Combinatorics} \textbf{78} (2020), 35--60.
Preprint: \url{https://arxiv.org/abs/1904.07646}.

\bibitem{burgess2022}
A. C. Burgess, P. Danziger and T. Traetta,
On the Oberwolfach problem for single-flip 2-factors via graceful labelings,
\emph{Journal of Combinatorial Theory, Series A}
\textbf{189} (2022), Article 105611.
\url{https://doi.org/10.1016/j.jcta.2022.105611}.
Preprint: \url{https://arxiv.org/abs/2010.07231}.

\bibitem{abrham1993}
J. Abrham,
Existence theorems for certain types of graceful valuations of snakes,
\emph{Congressus Numerantium} \textbf{93} (1993), 17--22.

\bibitem{chung1981}
F. R. K. Chung and F. K. Hwang,
Rotatability of trees,
\emph{Congressus Numerantium} \textbf{33} (1981), 239--250.

\bibitem{rofa2023}
R. I. Rofa,
0-rotatability of classes of rooted symmetric trees. Are rooted symmetric trees 0-rotatable?,
arXiv preprint (2023).
\url{https://arxiv.org/abs/2312.16235}.

\bibitem{rofa2026}
R. Rofa,
On the 0-rotatability of regular spider trees of leg length 4,
arXiv preprint (2026).
\url{https://arxiv.org/abs/2611.29448}.

\bibitem{superdock2014}
M. C. Superdock,
\emph{The Graceful Tree Conjecture: A Class of Graceful Diameter-6 Trees},
senior thesis, Princeton University, 2013; arXiv preprint, 2014.
\url{https://arxiv.org/abs/1403.1564}.

\end{thebibliography}
\end{document}